\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{listings}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{url}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareUrlCommand\code{\urlstyle{tt}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\grid}{G}
\newcommand{\capa}{\operatorname{cap}}

\setlist{itemsep=1pt,topsep=3pt}

\title{An upper bound $a(12) \le 276$ for the no-three-in-line problem\\
in the $12 \times 12 \times 12$ grid}
\author{Kohei Ogawa\\ \small Independent Researcher, Tokyo, Japan}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $a(n)$ be the maximum size of a subset of $\{0,\dots,n-1\}^3$ with no three points collinear in $\R^3$ (OEIS A399138). Axis-parallel lines give the elementary upper bound $a(n)\le 2n^2$, or $288$ for $n=12$. We prove $a(12)\le 276$, improving the elementary bound by $12$ and giving $179\le a(12)\le 276$ together with a $179$-point configuration of R.~Chen (a proposed OEIS edit) that we verify directly. We also prove that no linear relaxation built from inequalities valid on single affine planes (axis-parallel or oblique) can establish $a(12)\le 275$. Any legal set of $277$ points has a $24$-point section perpendicular to each axis; normalizing and coupling three orthogonal $24$-point sections reduces the bound to a finite elimination over all $4{,}348$ full and $7{,}978{,}804$ near-full $12\times 12$ boards. The proof is formalized in core Lean~4.24.0 (formal but not fully kernel-reduced, using \texttt{native\_decide}), rechecked by two separately implemented C++20 programs, and accompanied by an exact rational barrier certificate.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $\grid=\grid_n=\{0,1,\dots,n-1\}^3\subset\Z^3$. A set $S\subseteq\grid$ is \emph{legal} if no three distinct points of $S$ lie on a common line of $\R^3$; equivalently, $(q-p)\times(r-p)\ne 0$ for all distinct $p,q,r\in S$. Collinearity is the ordinary Euclidean one, not collinearity modulo $n$. Let $a(n)$ be the largest size of a legal subset of $\grid_n$; this is sequence A399138 of the OEIS~\cite{oeisA399138}.

Each of the $n^2$ lines parallel to a fixed coordinate axis contains at most two points of a legal set, giving the elementary upper bound $a(n)\le 2n^2$; for $n=12$ this is $288$. For lower bounds, Kudriashov~\cite{kudriashov2026} certifies $a(11)\ge 164$, which implies $a(12)\ge 164$ by monotonicity, and a $179$-point configuration by Rui Chen, submitted on 20 December 2026 as a proposed edit to OEIS~A399138 with the witness file \texttt{a399138\_2.txt}~\cite{oeisWitness179} (not yet approved at the time of writing), gives $a(12)\ge 179$. We verified this configuration directly by checking all $\binom{179}{3}=939{,}929$ triples with exact integer cross products, and include the file as an ancillary file.

We prove two main results for $n=12$: a new unconditional upper bound, and a barrier showing that no linear relaxation built from inequalities on single planes can prove a smaller bound.

\begin{theorem}\label{thm:main}
$a(12)\le 276$.
\end{theorem}

\begin{theorem}\label{thm:lp}
Let $s\in[0,1]^{\grid_{12}}$ be the constant vector $s_p=23/144$ for all $p\in\grid_{12}$. Then, for every affine plane $P\subset\R^3$ (axis-parallel or oblique), the restriction of $s$ to $P\cap\grid_{12}$ satisfies every linear inequality in the variables indexed by $P\cap\grid_{12}$ that holds for the indicator vector of every legal subset of $P\cap\grid_{12}$; moreover, $\sum_{p\in\ell\cap\grid_{12}}s_p\le 23/12<2$ for every line $\ell$ and $\sum_{p\in\grid_{12}}s_p=276$. Consequently, every single-plane linear relaxation of $a(12)$ has value at least $276$, and none proves $a(12)\le 275$.
\end{theorem}

Theorem~\ref{thm:main} is an upper bound only: we do not claim that $276$ points can be placed or that $a(12)\le 275$. Together with the $179$-point configuration verified above, it narrows the range to $179\le a(12)\le 276$, which is $12$ below the elementary bound $2n^2=288$. Figure~\ref{fig:bounds} places these bounds and the relaxation barrier of Theorem~\ref{thm:lp} on one axis.

\subsection{Background and related work}\label{sec:related}

The planar no-three-in-line problem asks for the largest subset of the $n\times n$ grid with no three points collinear. It goes back to Dudeney's puzzle with pawns~\cite[Problem~317]{dudeney1917}, asking for sixteen pawns on the $8\times 8$ board with no three in a straight line. Since each row carries at most two points, $2n$ is an obvious upper bound. The planar problem has been studied by construction, heuristics and computation, among others by Guy and Kelly~\cite{guykelly1968}, by Hall, Jackson, Sudbery and Wild~\cite{hall1975}, and by Flammenkamp~\cite{flammenkamp1992,flammenkamp1998}; see also the survey of Brass, Moser and Pach~\cite{brass2005}. The planar sections used below are instances of the $12\times 12$ problem, and the full sections are those attaining $2n=24$.

In three dimensions, P\'or and Wood~\cite{porwood2007} proved that $a(n)=\Theta(n^2)$: the upper bound $2n^2$ is elementary, and they established the lower bound $\Omega(n^2)$ via an explicit quadratic construction modulo primes $p\equiv 3\pmod 4$. Recently, Kudriashov~\cite{kudriashov2026} computed $a(1),\dots,a(6)$ exactly, obtaining $1,8,16,28,40,64$ through DRAT-certified unsatisfiability proofs, showed that $a(p)\ge p^2$ for every prime $p$, and certified the lower bounds $a(7)\ge 73$, $a(8)\ge 94$, $a(9)\ge 116$, $a(10)\ge 138$ and $a(11)\ge 164$. Nishida~\cite{nishida2026} subsequently improved the $n=7$ lower bound to $a(7)\ge 74$ with a computer-verified configuration. Usta~\cite{usta2026} gave a $117$-point configuration for $n=9$ and, testing whether full planar layers can occur at equally spaced heights, proved $a(9)\le 158$, $a(10)\le 198$ and $a(11)\le 239$, with the upper bounds formalized in Lean~4.

For $n\ge 7$ no exact value of $a(n)$ is known, and for $n=12$ we found no previously published upper bound below the elementary $2n^2=288$. On the software and methodological side, our Lean formalization builds on four MIT-licensed foundational files from Usta's repository~\cite{ustaRepo}, which formalizes parallel-layer bounds for smaller grids; choosing a full layer in each direction and eliminating the remaining layers by computation, Lee~\cite{leeA399138} reports the unformalized upper bounds $a(7)\le 88$ and $a(8)\le 118$, and ArtificialZeng~\cite{zengFourLayers}, using a full plane in each of the three directions, reports $86$ and $116$ for $n=7,8$ and $149$, $190$ and $231$ for $n=9,10,11$. We have not checked these repository claims. Yu~\cite{yu2026} gives a computer-assisted proof of $a(7)\le 80$, which includes a separate search over configurations with a full layer in every direction. These repositories are cited for the software and ideas they contributed. The bounds proved in this paper rest on the Lean formalization and the rational certificate described below, and the lower bounds used here come from the sources cited above.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=0.115cm,y=1cm,
  lab/.style={font=\footnotesize,inner sep=1.5pt},
  mk/.style={circle,draw=black,fill=black,inner sep=0pt,minimum size=5pt}]
% axis with ticks every 10 and labels every 20
\draw[thick] (158,0)--(292,0);
\foreach \val in {160,170,...,290} \draw (\val,0)--(\val,-0.12);
\foreach \val in {160,180,...,280} \node[font=\scriptsize,anchor=north] at (\val,-0.12) {$\val$};
% the interval [276,288] for the strongest single-plane relaxation
\fill[gray!40] (276,-0.78) rectangle (288,-0.62);
\draw (276,-0.78) rectangle (288,-0.62);
\node[lab,anchor=north east,align=right] at (288,-0.85)
  {value of the strongest single-plane relaxation lies in $[276,288]$\\
   (Theorem~\ref{thm:lp}; a limitation of that method)};
% markers and staggered labels with leader lines
\draw (164,0)--(164,1.05);
\node[lab,anchor=south west] at (164,1.05) {$164$: $a(11)$ witness~\cite{kudriashov2026}};
\draw (179,0)--(179,0.45);
\node[lab,anchor=south west] at (179,0.45) {$179$: Chen's witness~\cite{oeisWitness179}};
\draw (276,0)--(276,0.45);
\node[lab,anchor=south east] at (276,0.45) {$276$: Theorem~\ref{thm:main} (Lean)};
\draw (278,0)--(278,1.00);
\node[lab,anchor=south east] at (278,1.00) {$278$: C++, no $23$-point catalogue};
\draw (288,0)--(288,1.55);
\node[lab,anchor=south east] at (291,1.62) {$288=2n^2$: elementary bound};
\node[mk] at (164,0) {};
\node[mk] at (179,0) {};
\node[mk] at (276,0) {};
\node[mk] at (278,0) {};
\node[mk] at (288,0) {};
\end{tikzpicture}
\caption{Verified bounds for $a(12)$. Lower bounds: $164$ from Kudriashov's $n=11$ witness~\cite{kudriashov2026} by monotonicity, and $179$ from Chen's configuration~\cite{oeisWitness179} (a proposed OEIS edit, verified here). Upper bounds: $276$ (Theorem~\ref{thm:main}), $278$ (C++ check without a $23$-point catalogue, Appendix~\ref{app:cpp}) and $288=2n^2$. The grey interval concerns the single-plane relaxation method of Theorem~\ref{thm:lp} and does not bound $a(12)$ itself.}
\label{fig:bounds}
\end{figure}

Several computer-assisted proofs in combinatorics and discrete geometry have been verified in proof assistants, including the four-colour theorem in Coq~\cite{gonthier2008}, the Kepler conjecture in HOL Light and Isabelle~\cite{hales2017}, and the empty hexagon number in Lean~\cite{subercaseaux2024} (building on the computation of Heule and Scheucher~\cite{heulescheucher2024}). The present proof follows the same pattern of a formal statement paired with a finite computation and an explicit trusted computing base (Section~\ref{sec:verify}).

\subsection{Method and organization}\label{sec:contrib}

By Lemma~\ref{lem:three}, any legal set of $277$ points in $\grid_{12}$ contains a full ($24$-point) section perpendicular to each coordinate axis. Following the full-section approach that Lee~\cite{leeA399138} and ArtificialZeng~\cite{zengFourLayers} applied computationally for $n\le 11$, we work with these sections; what this paper adds is the case $n=12$, a catalogue of near-full boards proved complete in Lean, and a Lean formalization of this three-direction argument (Usta~\cite{usta2026} formalized the equally-spaced-layer bounds for $n=9,10,11$). After normalizing the three full sections nearest the centre by cube symmetries (Lemma~\ref{lem:normal}), we fix one full section in each direction and bound the size of every section parallel to them. Theorem~\ref{thm:lp} shows why this cannot be done one plane at a time: single-plane linear relaxations have value at least $276$. The proof of Theorem~\ref{thm:main} goes beyond single planes by coupling the three orthogonal full sections through two mechanisms: they must agree on their three pairwise intersection lines, and every line through points of two of them forbids lattice points in the parallel sections. The finite elimination runs over $56$ normalized index triples and complete catalogues of $4{,}348$ full and $7{,}978{,}804$ near-full ($23$-point) $12\times 12$ boards.

Section~\ref{sec:proof} gives the mathematical reduction and the proof of Theorem~\ref{thm:main}. Section~\ref{sec:lp} proves Theorem~\ref{thm:lp}. Section~\ref{sec:verify} summarizes the Lean~4 formalization, the two separately implemented C++20 cross-checks, and the trusted computing bases. Section~\ref{sec:open} discusses limitations and open problems. Appendix~\ref{app:verification} records the main Lean declarations, C++ stage counts, reproducibility commands, and measured runtimes.

\section{Reduction to three full sections}\label{sec:proof}

For $j\in\{0,\dots,11\}$ let $X_j=\{p\in\grid: p_1=j\}$, $Y_j=\{p: p_2=j\}$, $Z_j=\{p: p_3=j\}$ be the \emph{sections} perpendicular to the three axes. A legal subset of $\{0,\dots,11\}^2$ is called a \emph{board}; its rows and columns are the axis-parallel lines. Each section is identified with $\{0,\dots,11\}^2$ by deleting its fixed coordinate; the first remaining coordinate indexes rows and the second indexes columns. Thus the rows and columns of $X_j$ are indexed by $p_2$ and $p_3$, those of $Y_j$ by $p_1$ and $p_3$, and those of $Z_j$ by $p_1$ and $p_2$. This identification is an affine bijection, so $S\cap X_j$ is a board.

\begin{lemma}\label{lem:planar}
A board has at most $24$ points. A $24$-point board (\emph{full}) has exactly two points in every row and every column. A $23$-point board (\emph{near-full}) has exactly one row and exactly one column with a single point, and two points in every other row and column.
\end{lemma}

\begin{proof}
Each of the $12$ rows and $12$ columns is a line and carries at most two points, which gives the bound and the full case. For a $23$-point board the row deficits $2-|\text{row}\cap\text{board}|$ are nonnegative and sum to $1$, so exactly one row has a single point; the same holds for columns.
\end{proof}

Figure~\ref{fig:boards} shows a full board and a near-full board taken from the two catalogues described below.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.5cm,y=-0.5cm,
  pt/.style={circle,fill=black,inner sep=0pt,minimum size=5.5pt}]
% (a) the first full board of results/full-12.txt
\begin{scope}
\foreach \i in {1,...,11} {\draw[gray!60] (\i,0)--(\i,12); \draw[gray!60] (0,\i)--(12,\i);}
\draw (0,0) rectangle (12,12);
\foreach \i in {0,...,11} {
  \node[font=\scriptsize,anchor=south] at (\i+0.5,0) {\i};
  \node[font=\scriptsize,anchor=east] at (0,\i+0.5) {\i};}
\foreach \pr/\pc in {0/0,0/1,1/5,1/8,2/4,2/7,3/1,3/4,4/3,4/10,5/9,5/11,6/9,6/11,7/6,7/10,8/0,8/2,9/2,9/6,10/3,10/8,11/5,11/7}
  \node[pt] at (\pc+0.5,\pr+0.5) {};
\node[anchor=north,font=\small] at (6,12.2) {(a) full board, $24$ points};
\end{scope}
% (b) the first board of hybrid/nofull/near_sample.txt; row 0 and column 6 have one point
\begin{scope}[xshift=7.6cm]
\fill[gray!22] (0,0) rectangle (12,1);
\fill[gray!22] (6,0) rectangle (7,12);
\foreach \i in {1,...,11} {\draw[gray!60] (\i,0)--(\i,12); \draw[gray!60] (0,\i)--(12,\i);}
\draw (0,0) rectangle (12,12);
\foreach \i in {0,...,11} {
  \node[font=\scriptsize,anchor=south] at (\i+0.5,0) {\i};
  \node[font=\scriptsize,anchor=east] at (0,\i+0.5) {\i};}
\foreach \pr/\pc in {0/0,1/0,1/2,2/5,2/7,3/9,3/11,4/1,4/9,5/3,5/4,6/8,6/10,7/1,7/11,8/8,8/10,9/2,9/3,10/5,10/7,11/4,11/6}
  \node[pt] at (\pc+0.5,\pr+0.5) {};
\node[anchor=north,font=\small] at (6,12.2) {(b) near-full board, $23$ points};
\end{scope}
\end{tikzpicture}
\caption{Boards from the catalogues; rows are numbered from top to bottom and columns from left to right. (a) The first board of \texttt{results/full-12.txt}. (b) The first board of \texttt{hybrid/nofull/near\_sample.txt}; its single-point row $0$ and single-point column $6$ are shaded.}
\label{fig:boards}
\end{figure}

A section of $S$ with $24$ points is called \emph{full}.

\begin{lemma}\label{lem:three}
Let $S\subseteq\grid_{12}$ be legal and let $f$ be the number of full sections of $S$ perpendicular to a fixed axis. Then $|S|\le 276+f$. In particular, if $|S|\ge 277$, then $S$ has a full section perpendicular to each axis, and if $|S|\ge 276+t$, then it has at least $t$ in each direction.
\end{lemma}

\begin{proof}
Summing Lemma~\ref{lem:planar} over the $12$ parallel sections gives $|S|\le 24f+23(12-f)=276+f$.
\end{proof}

For an index $j$ let $\delta(j)=\min(j,11-j)$; larger $\delta$ means closer to the centre.

\begin{lemma}[Normalization]\label{lem:normal}
Let $S\subseteq\grid_{12}$ be legal with $|S|\ge 277$. There are a symmetry $g$ of the cube (a permutation of the axes composed with reflections $t\mapsto 11-t$) and indices $0\le x\le y\le z\le 5$ such that $T=g(S)$ is legal, $|T|=|S|$, the sections $X_x$, $Y_y$, $Z_z$ of $T$ are full, and every full section $X_j$, $Y_j$, $Z_j$ of $T$ satisfies $\delta(j)\le x$, $\delta(j)\le y$, $\delta(j)\le z$ respectively.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:three} each direction has a full section; choose one maximizing $\delta$. Reflecting an axis whose chosen index exceeds $5$ makes the index equal to its $\delta$-value, and permuting the axes sorts the three indices. These maps are affine bijections of $\grid$, so they preserve legality. They act on the whole set; no symmetry of $S$ is assumed.
\end{proof}

There are $\binom{8}{3}=56$ triples $(x,y,z)$ with $0\le x\le y\le z\le 5$. Fix one and put $A=T\cap X_x$, $B=T\cap Y_y$, $C=T\cap Z_z$, three full boards. They are constrained in two ways (Figure~\ref{fig:sections}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x={(-0.234cm,-0.165cm)},y={(0.4125cm,0cm)},z={(0cm,0.4125cm)},
  pt/.style={circle,fill=black,inner sep=0pt,minimum size=4.5pt},
  lab/.style={font=\small}]
% the cube [0,11]^3 and the coordinate directions
\draw[black] (0,0,0)--(11,0,0)--(11,11,0)--(0,11,0)--cycle
  (0,0,11)--(11,0,11)--(11,11,11)--(0,11,11)--cycle
  (0,0,0)--(0,0,11) (11,0,0)--(11,0,11) (11,11,0)--(11,11,11) (0,11,0)--(0,11,11);
\draw[->] (11,0,0)--(12.5,0,0) node[anchor=north east,lab]{$p_1$};
\draw[->] (0,11,0)--(0,12.5,0) node[anchor=west,lab]{$p_2$};
\draw[->] (0,0,11)--(0,0,12.5) node[anchor=south,lab]{$p_3$};
% the full sections C = Z_z, B = Y_y, A = X_x and the parallel section Z_j
\filldraw[fill=gray!25,fill opacity=0.45,draw=black] (0,0,5)--(11,0,5)--(11,11,5)--(0,11,5)--cycle;
\filldraw[fill=gray!35,fill opacity=0.35,draw=black] (0,4,0)--(11,4,0)--(11,4,11)--(0,4,11)--cycle;
\filldraw[fill=gray!12,fill opacity=0.45,draw=black] (2,0,0)--(2,11,0)--(2,11,11)--(2,0,11)--cycle;
\draw[dashed] (0,0,9)--(11,0,9)--(11,11,9)--(0,11,9)--cycle;
\node[anchor=south east,lab] at (2,0,11) {$A=T\cap X_x$};
\node[anchor=south,lab] at (0,4,11) {$B=T\cap Y_y$};
\node[anchor=west,lab] at (0,11,5) {$C=T\cap Z_z$};
\node[anchor=west,lab] at (0,11,9) {$Z_j$};
% intersection lines of A, B, C, and the two determined lines of Z_j
\draw[very thick] (2,4,0)--(2,4,11) (2,0,5)--(2,11,5) (0,4,5)--(11,4,5);
\draw[very thick,dashed] (2,0,9)--(2,11,9) (0,4,9)--(11,4,9);
\foreach \pa/\pb/\pc in {2/4/1,2/4/7,2/0/5,2/10/5,7/4/5,11/4/5,2/1/9,2/10/9,6/4/9,10/4/9}
  \node[pt] at (\pa,\pb,\pc) {};
% a line through a in A and b in B forbids the cell f of Z_j
\draw[semithick] (2,8,3)--(8,0,9);
\node[pt,label={[lab]right:$a$}] at (2,8,3) {};
\node[pt,label={[lab]above right:$b$}] at (5,4,6) {};
\node[font=\large] at (8,0,9) {$\times$};
\node[anchor=east,lab,xshift=-3pt] at (8,0,9) {$f$};
\node[anchor=north,lab] at (canvas cs:x=1cm,y=-2.6cm) {(a)};
\end{tikzpicture}%
\hspace{0.5cm}%
\begin{tikzpicture}[x=0.38cm,y=-0.38cm,
  pt/.style={circle,fill=black,inner sep=0pt,minimum size=4.5pt},
  lab/.style={font=\small}]
% the section Z_9 as a board: rows p_1 (top to bottom), columns p_2 (left to right)
\fill[gray!20] (0,2) rectangle (12,3);
\fill[gray!20] (4,0) rectangle (5,12);
\foreach \i in {1,...,11} {\draw[gray!60] (\i,0)--(\i,12); \draw[gray!60] (0,\i)--(12,\i);}
\draw (0,0) rectangle (12,12);
\foreach \i in {0,...,11} {
  \node[font=\scriptsize,anchor=south] at (\i+0.5,0) {\i};
  \node[font=\scriptsize,anchor=east] at (0,\i+0.5) {\i};}
\node[lab] at (6,-1.6) {$p_2$};
\node[lab] at (-1.6,6) {$p_1$};
\node[font=\footnotesize,fill=gray!20,inner sep=1pt] at (7.5,2.5) {row $x$};
\node[font=\footnotesize,anchor=north] at (4.5,12.05) {column $y$};
\foreach \pr/\pc in {2/1,2/10,6/4,10/4}
  \node[pt] at (\pc+0.5,\pr+0.5) {};
\draw[thick] (0.2,8.2)--(0.8,8.8) (0.2,8.8)--(0.8,8.2);
\node[lab] at (1.5,8.5) {$f$};
\node[anchor=north,lab] at (6,13.2) {(b) $Z_9$, schematic};
\end{tikzpicture}
\caption{(a) The full boards $A=T\cap X_x$, $B=T\cap Y_y$, $C=T\cap Z_z$ and a parallel section $Z_j$ (dashed), for $(x,y,z,j)=(2,4,5,9)$. (b) The board $Z_9$: the determined row $x$ and column $y$, and the cell $f=2b-a$ forbidden by the line through $a\in A$ and $b\in B$. Schematic; the points are not part of a solution.}
\label{fig:sections}
\end{figure}

\emph{Intersection agreement.} The sections $X_x$ and $Y_y$ meet in the line $\{(x,y,t)\}$, which is row $y$ of $A$ and row $x$ of $B$. Likewise $X_x\cap Z_z=\{(x,t,z)\}$ is column $z$ of $A$ and row $x$ of $C$, and $Y_y\cap Z_z=\{(t,y,z)\}$ is column $z$ of $B$ and column $y$ of $C$. On each of these lines both boards induce the same set, which has exactly two points by Lemma~\ref{lem:planar}.

\emph{Collinearity in the union.} If three collinear points of $A\cup B\cup C$ include two points of one section, the whole line lies in that section, contradicting the legality of that board. Hence it suffices to test lines through distinct points $a\in A$ and $b\in B$ against $C$. The lattice points of the line $ab$ are $a+k(b-a)/g$, $k\in\Z$, where $g$ is the gcd of the coordinates of $b-a$; so the forbidden lattice points on the line $ab$ include points outside the segment $[a,b]$ as well as points forming unequally spaced triples with $a$ and $b$.

\emph{Forbidden cells and capacities.} Any two distinct points $u,v\in A\cup B\cup C$ forbid every other lattice point of the line $uv$. Fix the direction of $Z$ and an index $j\ne z$. The section $Z_j$ meets $X_x$ in its row $x$ and $Y_y$ in its column $y$; on these two lines $T$ is determined by column $j$ of $A$ and column $j$ of $B$. Forbidden cells in $Z_j$ are generated from the pairs $(A,B)$, $(C,A)$ and $(C,B)$; a pair inside one section adds nothing new, because its line lies in that section and meets $Z_j$, if at all, only on one of the two determined lines. Set $\capa_z(j)=24$ if some full board agrees with $A$ and $B$ on these lines and avoids all forbidden cells, and the index satisfies $\delta(j)\le z$; otherwise $\capa_z(j)=23$ if some near-full board agrees with $A$ and $B$ on the two lines and avoids the forbidden cells; otherwise $\capa_z(j)=22$. Put $\capa_z(z)=24$. The capacities $\capa_x$ and $\capa_y$ of the sections $X_j$ and $Y_j$ are defined in the same way with the roles of the axes permuted.

In Figure~\ref{fig:sections}(a) the three thick lines are the intersection lines, each carrying exactly two points of $T$, and the thick dashed lines are $X_x\cap Z_j$ (row $x$ of $Z_j$) and $Y_y\cap Z_j$ (column $y$ of $Z_j$). Panel~(b) draws $Z_9$ as a board, with rows indexed by $p_1$ from top to bottom and columns indexed by $p_2$ from left to right. Its row $x=2$ carries the points in columns $1$ and $10$ given by column $9$ of $A$, and its column $y=4$ carries the points in rows $6$ and $10$ given by column $9$ of $B$. The line through $a=(2,8,3)\in A$ and $b=(5,4,6)\in B$ forbids the cell $f=2b-a=(8,0,9)$, which is row $8$ and column $0$ of $Z_9$ and lies outside the segment $[a,b]$.

\begin{lemma}\label{lem:capacity}
For every $j$, $|T\cap Z_j|\le\capa_z(j)$. If $f_z$ indices have capacity $24$ (including $z$) and $b_z$ indices have capacity $22$, then
\[
|T|\;\le\;\sum_{j=0}^{11}\capa_z(j)\;=\;24f_z+23(12-f_z-b_z)+22b_z\;=\;276+f_z-b_z .
\]
The same holds for the directions of $X$ and $Y$. Consequently, if $f_d\le b_d$ for at least one direction $d$, then $|T|\le 276$.
\end{lemma}

\begin{proof}
$T\cap Z_j$ is a board satisfying every constraint in the definition of $\capa_z(j)$, with at most $24$ points by Lemma~\ref{lem:planar}. If it has $24$ or $23$ points it is a full or near-full board meeting those constraints, hence it occurs in the corresponding complete catalogue (below); if it is full, then $\delta(j)\le z$ by Lemma~\ref{lem:normal}.
\end{proof}

Each capacity bounds its own section; the sections need not be simultaneously realizable. A capacity can only increase if a forbidden cell is omitted, if the centrality condition is postponed, or if a table lookup returns extra candidate boards, so such relaxations are safe.

\paragraph{Planar catalogues.}
There are $4{,}348$ full $12\times 12$ boards (in agreement with OEIS~A000755~\cite{oeisA000755}), enumerated row by row by placing a pair in each row and forbidding cells on lines through already chosen pairs. There are $7{,}978{,}804$ near-full boards. Independent reflections of rows and columns move the single-point row and the column of its point into $\{0,\dots,5\}$, giving $36$ cases; the other $11$ rows are filled with pairs. Since exactly one of an index $r$ and its reflection $11-r$ lies in $\{0,\dots,5\}$, every solution has exactly four distinct reflection images, of which exactly one is normalized.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose $S$ is legal with $|S|\ge 277$, and let $T$, $(x,y,z)$ and $A,B,C$ be as in Lemma~\ref{lem:normal}. The boards $A,B,C$ occur in the complete full catalogue, and by Lemma~\ref{lem:capacity} $|T|\le 276+f_d-b_d$ for each direction $d$. The finite computation \code{Cross.scan276} (Section~\ref{sec:verify} and Appendix~\ref{app:lean}) checks, for each of the $56$ index triples and each triple of catalogue boards that agree on the three intersection lines and have a legal union, that $f_d\le b_d$ for some direction $d$, with capacities computed from the two catalogues as above. Hence $|T|\le 276<|S|$, a contradiction. In Lean this deduction is \code{Cross.run_sound}, and \code{assemble276} combines it with the two finite computations \code{verifiedPool12} and \code{Cross.scan276}.
\end{proof}

The Lean computation records no intermediate counts. The C++ cross-checks (Appendix~\ref{app:cpp}) find $46{,}349{,}713$ triples of full boards that agree on the intersection lines, of which $5{,}639{,}103$ have a legal union, and eliminate all of them.

\section{Single-plane relaxations cannot prove \texorpdfstring{$a(12)\le 275$}{a(12) <= 275}}\label{sec:lp}

The bound $276=12\cdot 23$ is the threshold at which Lemma~\ref{lem:three} stops applying: that lemma alone does not rule out a legal set of $276$ points with twelve $23$-point sections in one direction and no full section. We now formalize single-plane relaxations and prove Theorem~\ref{thm:lp}.

\begin{definition}\label{def:lp}
For an affine plane $P\subset\R^3$ let $L_P=P\cap\grid_{12}$. A \emph{single-plane inequality} on $P$ is a linear inequality $\sum_{p\in L_P}c_p s_p\le d$ satisfied by the indicator vector of every legal subset of $L_P$. A \emph{single-plane relaxation} is a set $R=\{s\in[0,1]^{\grid_{12}} : s \text{ satisfies every inequality in } \mathcal{F}\}$, where $\mathcal{F}$ is any family of single-plane inequalities on arbitrary planes, axis-parallel or oblique. Its value is $\max\{\sum_{p}s_p : s\in R\}$.
\end{definition}

Every legal subset of $\grid_{12}$ has its indicator vector in every single-plane relaxation, so the value of any such relaxation is an upper bound for $a(12)$.

\begin{proof}[Proof of Theorem~\ref{thm:lp}]
\emph{The square.} The file \code{hybrid/nofull/uniform23.txt} lists $21$ legal $23$-point boards, each with a rational probability. Choosing a board with these probabilities and applying one of the $8$ symmetries of the square uniformly at random defines a distribution $\mu$ on $21\times 8=168$ boards. The script \code{hybrid/nofull/relax.py} verifies in exact rational arithmetic that the total probability is $1$, that each of the $168$ boards is legal, and that each of the $144$ cells has marginal probability exactly $23/144$. Hence the constant vector $23/144$ on the square is a convex combination of indicator vectors of legal boards.

\emph{Arbitrary planes.} Let $P=\{\alpha p_1+\beta p_2+\gamma p_3=\eta\}$, and assume without loss of generality $\gamma\ne 0$. The projection $\pi(p)=(p_1,p_2)$ restricted to $P$ is an affine bijection $P\to\R^2$, so it preserves and reflects collinearity, and $\pi(L_P)\subseteq\{0,\dots,11\}^2$. Draw $B\sim\mu$ and put $B_P=\pi^{-1}(B)\cap L_P$. Three collinear points of $B_P$ would map to three collinear points of $B$, so $B_P$ is legal, and $\Pr[p\in B_P]=\Pr[\pi(p)\in B]=23/144$ for $p\in L_P$. Thus $s|_{L_P}=\mathbb{E}[\mathbf{1}_{B_P}]$ is a convex combination of indicators of legal subsets of $L_P$ and satisfies every single-plane inequality on $P$.

\emph{Lines and total.} Along a line some coordinate is nonconstant and takes each value at most once, so $|\ell\cap\grid|\le 12$ and the sum is at most $12\cdot 23/144=23/12<2$. The total is $12^3\cdot 23/144=276$.
\end{proof}

\begin{remark}\label{rem:lp}
Theorem~\ref{thm:lp} concerns single-plane linear relaxations; it gives no construction of $276$ points and does not use the near-full catalogue. It gives a lower bound on the value of such relaxations: since the row inequalities of axis-parallel sections are single-plane inequalities, the strongest single-plane relaxation has value in $[276,288]$, and its exact value is not determined here. The proof of Theorem~\ref{thm:main} goes beyond single planes because intersection agreement and forbidden cells couple three sections.
\end{remark}

\section{Verification summary}\label{sec:verify}

File paths such as \code{lean/check276.sh} and \code{hybrid/check.sh} refer to the repository archived on Zenodo~\cite{ogawaZenodo}. The ancillary files of this deposit contain the Lean sources (without the four files reused from Usta's repository), the log of the recorded Lean build (as \code{verification276.log}), and the $179$-point configuration.

The reduction of Section~\ref{sec:proof} is short enough to be checked by hand; only the planar catalogues and the finite elimination over the $5{,}639{,}103$ triples with a legal union are delegated to computation. Theorem~\ref{thm:main} is formalized in core Lean~4.24.0~\cite{lean4} (no Mathlib) and rechecked by two separately implemented C++20 programs; Theorem~\ref{thm:lp} is supported by an exact rational certificate. All source code, proofs and logs are archived on Zenodo~\cite{ogawaZenodo} and mirrored on GitHub~\cite{ogawaGitHub}.

\paragraph{Formal statement.}
In \code{lean/NoThreeInCube.lean}, \code{Point} is \code{Int}$\,\times\,$\code{Int}$\,\times\,$\code{Int}; \texttt{InGrid n p} states that each coordinate of \code{p} lies in $\{0,\dots,n-1\}$; \texttt{Collinear a b c} states that the three components of $(b-a)\times(c-a)$ vanish; and \texttt{NoThreeCollinear S} states that no three distinct members of \code{S} are collinear. The main theorem, in \code{lean/Bound276.lean}, is
\begin{lstlisting}
theorem a12_le_276 (S : List Point) (nd : S.Nodup)
    (grid : $\forall$ p $\in$ S, InGrid 12 p) (nt : NoThreeCollinear S) :
    S.length $\le$ 276 :=
  assemble276 verifiedPool12 Cross.scan276 S nd grid nt
\end{lstlisting}
No symmetry of the point set and no correctness of any external search or enumeration is assumed. The file \code{lean/Audit276.lean} restates the bound using only integer coordinates, without any project-specific definition:
\begin{lstlisting}
def OrdinaryCubeBound (n b : Nat) : Prop :=
  $\forall$ S : List (Int $\times$ Int $\times$ Int), S.Nodup $\to$
    ($\forall$ p $\in$ S, (0 $\le$ p.1 $\wedge$ p.1 < (n:Int)) $\wedge$
      (0 $\le$ p.2.1 $\wedge$ p.2.1 < (n:Int)) $\wedge$ (0 $\le$ p.2.2 $\wedge$ p.2.2 < (n:Int))) $\to$
    ($\forall$ p $\in$ S, $\forall$ q $\in$ S, $\forall$ r $\in$ S, p $\ne$ q $\to$ q $\ne$ r $\to$ p $\ne$ r $\to$
      $\neg$ ((q.1 - p.1)*(r.2.1 - p.2.1) = (q.2.1 - p.2.1)*(r.1 - p.1) $\wedge$
         (q.2.1 - p.2.1)*(r.2.2 - p.2.2) = (q.2.2 - p.2.2)*(r.2.1 - p.2.1) $\wedge$
         (q.2.2 - p.2.2)*(r.1 - p.1) = (q.1 - p.1)*(r.2.2 - p.2.2))) $\to$
    S.length $\le$ b

theorem boundInCoordinates : OrdinaryCubeBound 12 276 := FullPlanes.a12_le_276
\end{lstlisting}

\paragraph{Axioms and trust boundary.}
The general reasoning and both catalogue completeness proofs (\code{masks_complete} and \code{near_complete}) depend only on \code{propext}, \code{Classical.choice} and \code{Quot.sound}. The two large finite computations, \code{verifiedPool12} and \code{Cross.scan276}, are evaluated with \code{native_decide}, adding \code{Lean.ofReduceBool} and \code{Lean.trustCompiler}:
\begin{lstlisting}[mathescape=false]
'FullPlanes.a12_le_276' depends on axioms: [propext, Classical.choice,
  Lean.ofReduceBool, Lean.trustCompiler, Quot.sound]
\end{lstlisting}
The proof is therefore formal but not fully kernel-reduced. The Lean sources use no \code{implemented_by}, \code{extern} or \code{unsafe}; all $17/17$ automated axiom checks in \code{Audit276.lean} pass with zero \code{sorryAx}. Because Lean's \code{native_decide} trusts the Lean compiler, two separately implemented C++20 programs sharing no source code recheck the finite elimination in different stage orders and both end at zero surviving triples; the main declarations, intermediate counts, native-evaluation build mechanics, and reproduction runtimes ($922$~s for Lean and $454$~s for C++ on one Linux x86-64 machine) are documented in Appendix~\ref{app:verification}. Table~\ref{tab:tcb} summarizes the trusted computing bases.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.16\textwidth}>{\raggedright\arraybackslash}p{0.30\textwidth}>{\raggedright\arraybackslash}p{0.46\textwidth}@{}}
\toprule
Layer & Establishes & Trusted computing base \\
\midrule
Lean~4 proof & Theorem~\ref{thm:main} as \texttt{OrdinaryCubeBound 12 276}, catalogues proved complete in Lean & Lean kernel; through \code{native_decide} (\code{Lean.ofReduceBool}, \code{Lean.trustCompiler}) also the Lean compiler and runtime, the generated C code, the bundled \code{leanc} and the loaded \code{Main.so}. Core Lean only, no Mathlib. \\
Two C++20 programs & Elimination of all triples (bound $276$); bound $278$ without a $23$-point catalogue & The programs, the C++ compiler, runtime and hardware. The programs share no source code; they share the near-full catalogue file from one generator, and the second reads \code{results/full-12.txt}, the list matched by \code{CheckPool12.lean}. \\
LP certificate & Theorem~\ref{thm:lp} on the $12\times12$ square & \code{relax.py} and Python exact rational arithmetic; the extension to oblique planes is the proof of Theorem~\ref{thm:lp}. \\
\bottomrule
\end{tabular}
\caption{The three verification layers and their trusted computing bases.}
\label{tab:tcb}
\end{table}

Theorem~\ref{thm:main} is established by the Lean layer under its trust base; the C++ layer rechecks the elimination under a disjoint toolchain (the two C++ programs were compiled with the same compiler on the same machine, so a compiler or hardware fault would be common to both C++ rechecks). The LP certificate concerns a proof method and is not used in the proof of Theorem~\ref{thm:main}.

\section{Limitations and open problems}\label{sec:open}

The verification is limited by the trust bases listed in Table~\ref{tab:tcb}. The following questions remain open.

\begin{enumerate}[leftmargin=1.8em]
\item Determine $a(12)$. The verified bounds are $179\le a(12)\le 276$, with $179$ given by Chen's configuration~\cite{oeisWitness179}, verified here (and $164$ implied by Kudriashov's $n=11$ witness~\cite{kudriashov2026}) against the upper bound $276$ of Theorem~\ref{thm:main}.
\item Can $a(12)\le 275$ be proved by an argument that uses the joint consistency of several sections or integrality? By Theorem~\ref{thm:lp}, single-plane linear relaxations cannot; a natural next class, whose strength we do not determine, is inequalities valid on unions of two orthogonal sections, the coupling exploited by Theorem~\ref{thm:main}. The value of the strongest single-plane relaxation, somewhere in $[276,288]$, is also open; by the proof of Theorem~\ref{thm:lp} it would be $288$ if the constant vector $1/6$ on the square were a convex combination of full boards.
\item Exclude a legal set $T$ with $|T|=276$. The present argument excludes no such set, since $f_d\le b_d$ yields only $|T|\le 276$. Two cases arise.
(i) \emph{Every direction has a full section.} Then the proof of Lemma~\ref{lem:normal} applies, and $|T|=276$ forces $f_d\ge b_d$ in every direction, so it would suffice to rerun the finite elimination with the strict test $f_d<b_d$. The archived Lean and C++ checks use only $f_d\le b_d$ (the command-line target of \code{hybrid/cross.cpp} is $276+t$ with $t\ge 1$), so this case has not been checked.
(ii) \emph{Some direction, say that of $Z$, has no full section.} Then all twelve sections $Z_j$ have $23$ points and the argument has no full section to start from in that direction. Row $r$ of $Z_j$ lies in $X_r$, so exactly $24-|T\cap X_r|$ of the sections $Z_j$ have their single-point row at index $r$; if the direction of $X$ also has no full section, every row index occurs exactly once. Columns of $Z_j$ lie in the sections $Y_c$ and behave in the same way.
\end{enumerate}

\paragraph{Methodology and AI disclosure.}
Inspired by human memory, recall, and reasoning over knowledge, the investigation tracked proven bounds, open gaps, and method barriers separately when choosing the next proof step.
This workflow reflects the author's background outside pure mathematics (spanning Library and Information Science, Human-Computer Interaction research, artistic practice, and a database-engineering approach to AI agent and harness systems) and an ongoing personal inquiry into how memory, encoding, and recall shape reasoning under strict boundaries.
Computer-assisted search and AI coding assistants were used to develop the search and verification code, organize proof attempts, and draft text, but remain strictly outside the proof's trusted base: no unverified AI output is relied upon as a mathematical argument.
Correctness of Theorem~\ref{thm:main} rests on the formal Lean~4 proof (with rechecks by the two separately implemented C++20 programs), and correctness of Theorem~\ref{thm:lp} rests on the exact rational certificate; all of these can be rerun from source.

\subsection*{Acknowledgments}
The author thanks \"Umit Kaan Usta for the MIT-licensed Lean~4 codebase~\cite{ustaRepo}, Lee Jaewoo for the orthogonal-plane approach~\cite{leeA399138}, and ArtificialZeng for the three-direction full-plane idea~\cite{zengFourLayers}.

\appendix

\section{Verification engineering and reproducibility}\label{app:verification}

This appendix records the structure of the Lean~4 proof, the separately implemented C++20 cross-checks, and the reproduction commands and runtimes from the archived repository~\cite{ogawaZenodo,ogawaGitHub}. Figure~\ref{fig:layers} shows how the Lean declarations, C++ programs, and data files depend on one another.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  decl/.style={draw=black,thin,font=\footnotesize\ttfamily,inner sep=3pt,align=center},
  nat/.style={decl,fill=gray!20},
  data/.style={draw=black,thin,font=\footnotesize,inner sep=3pt,align=center},
  note/.style={font=\scriptsize,align=center},
  arr/.style={-{Stealth[length=4pt]},thin},
  layer/.style={font=\small\bfseries,anchor=south west,inner sep=1pt}]
% Lean layer: an arrow points from a premise to the declaration whose proof uses it
\draw[thin] (-0.1,0.75) rectangle (7.9,-6.0);
\node[layer] at (-0.1,0.78) {Lean layer (core Lean 4.24.0)};
\node[decl] (bic) at (3.9,-0.1) {boundInCoordinates\\: OrdinaryCubeBound 12 276};
\node[decl] (a12) at (3.9,-1.45) {FullPlanes.a12\_le\_276};
\node[nat] (pool) at (1.3,-2.8) {verifiedPool12\\{\scriptsize(native\_decide)}};
\node[decl] (asm) at (3.9,-2.8) {assemble276};
\node[nat] (scan) at (6.5,-2.8) {Cross.scan276\\{\scriptsize(native\_decide)}};
\node[decl] (mc) at (1.3,-4.2) {masks\_complete};
\node[decl] (rs) at (3.9,-4.2) {Cross.run\_sound};
\node[decl] (nc) at (6.5,-4.2) {near\_complete};
\node[decl] (nm) at (3.9,-5.4) {normalized};
\draw[arr] (a12)--(bic);
\draw[arr] (pool)--(a12);
\draw[arr] (asm)--(a12);
\draw[arr] (scan)--(a12);
\draw[arr] (mc)--(asm);
\draw[arr] (rs)--(asm);
\draw[arr] (nc)--(asm);
\draw[arr] (nm)--(rs);
% C++ layer: an arrow points from a file to the program that reads it
\draw[thin] (8.3,0.75) rectangle (16.0,-4.2);
\node[layer] at (8.3,0.78) {C++20 layer};
\node[decl] (gen) at (10.3,-0.1) {hybrid/nofull/near.cpp};
\node[data] (full) at (14.1,-0.1) {\texttt{results/full-12.txt}\\{\scriptsize 4,348 full boards}};
\node[data] (cat) at (10.3,-1.45) {near-full catalogue file\\{\scriptsize 7,978,804 boards}};
\node[decl] (pri) at (9.95,-2.8) {hybrid/cross.cpp};
\node[decl] (sec) at (13.85,-2.8) {hybrid/independent/\\cross.cpp};
\node[note,anchor=north] at (9.95,-3.15) {primary program;\\regenerates the\\4,348 full boards};
\node[note,anchor=north] at (13.85,-3.45) {second program};
\draw[arr] (gen)--(cat);
\draw[arr] (cat)--(pri);
\draw[arr] (cat)--(sec);
\draw[arr] (full)--(sec);
% LP layer
\draw[thin] (8.3,-4.55) rectangle (16.0,-6.0);
\node[layer,anchor=north west] at (8.3,-4.55) {LP layer};
\node[decl] (rel) at (9.9,-5.4) {hybrid/nofull/\\relax.py};
\node[note,anchor=west] (lp) at (11.7,-5.25) {exact rational certificate\\for Theorem~\ref{thm:lp};\\not used in the proof\\of Theorem~\ref{thm:main}};
\draw[arr] (rel)--(lp);
\end{tikzpicture}
\caption{Verification layers. Lean layer (no Mathlib): an arrow points from a declaration to one whose proof uses it, directly or through auxiliary lemmas (Table~\ref{tab:lean}); the two grey nodes are evaluated with \texttt{native\_decide}. The Lean proof reads no file of the C++ layer. C++ layer: an arrow points from a file to a program that reads it. Both programs read the same near-full catalogue file from the single generator \texttt{nofull/near.cpp}; the second program reads \texttt{results/full-12.txt}, the list matched by \texttt{CheckPool12.lean}, whereas the primary program regenerates the full boards itself.}
\label{fig:layers}
\end{figure}

\subsection{Structure of the Lean~4 proof}\label{app:lean}

The proof uses core Lean~4.24.0 only. Four foundational files (\code{NoThreeInCube.lean}, \code{Planes.lean}, \code{Coverage.lean}, \code{Layers.lean}) and \code{lean-toolchain} are reused from Usta's repository~\cite{ustaRepo} under its MIT license (\code{lean/LICENSE-Usta}). Table~\ref{tab:lean} lists the main declarations.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.58\textwidth}@{}}
\toprule
Declaration (file) & Content \\
\midrule
\code{normalized} (\code{Normalize.lean}) & Lemma~\ref{lem:normal}; centrality is the predicate \code{Central}. \\
\code{masks_complete} (\code{CatalogProof.lean}) & Completeness of the enumerator of full boards. \\
\code{verifiedPool12} (\code{CheckPool12.lean}) & \texttt{(masks 12).mergeSort = pool12}: the full boards re-enumerated in Lean equal, as a sorted list, the $4{,}348$ entries of \code{Pool12.lean}; \code{catalog24_correct} transfers completeness. \\
\code{near_complete} (\code{NearProof.lean}) & Completeness of the near-full enumeration; no external file of $23$-point boards is used. \\
\code{badLines_safe} (\code{Space.lean}) & A cell is forbidden only after distinctness and a vanishing cross product over $\Z$ are confirmed. \\
\code{Cross.ruled_bound}, \code{ruled_sound}, \code{eliminate_sound}, \code{run_sound} (\code{CrossQuota.lean}, \code{CrossProof.lean}) & Lemma~\ref{lem:capacity}; the triple of any counterexample is examined and cannot be wrongly rejected. \\
\code{Cross.scan276} (\code{Run276.lean}) & \texttt{run pool12 (nearMasks ()) = true}: all $56$ triples ($21$ pairs $(x,y)$, each with all $y\le z<6$). \\
\code{assemble276} (\code{Assemble276.lean}) & Derives the bound from the two finite computations without native evaluation. \\
\bottomrule
\end{tabular}
\caption{Main declarations of the Lean proof (namespace \texttt{FullPlanes}, directory \texttt{lean/}). \texttt{Regression276.lean} holds auxiliary examples that are not premises of the theorem; it also uses \texttt{native\_decide}.}
\label{tab:lean}
\end{table}

\paragraph{Native evaluation.}
The script \code{lean/check276.sh} does not use Lake. It compiles $16$ modules, including those that define the computations, to C with \texttt{lean -c}, links the generated C into a shared library \code{Main.so} with the bundled \code{leanc}, and loads it with \code{--load-dynlib=./Main.so} when elaborating \code{CheckPool12.lean}, \code{Run276.lean} and \code{Regression276.lean}, the modules that call \code{native_decide}. This is why the generated C code, \code{leanc} and \code{Main.so} belong to the trusted base (Table~\ref{tab:tcb}). The recorded build used Lean~4.24.0, commit \texttt{797c613eb9b6d4ec95db23e3e00af9ac6657f24b} (\code{lean/verification276.txt}).

\subsection{Separately implemented C++20 cross-checks}\label{app:cpp}

Because the Lean layer trusts the compiler, the elimination is rechecked by two C++20 programs in \code{hybrid/}. They share no source code: the primary program \code{hybrid/cross.cpp} builds on \code{planes.hpp} and \code{triples.hpp}, while the second, \code{hybrid/independent/cross.cpp}, includes only the standard library. Like the Lean code, both look up candidate boards by the two point positions on each intersection line. The primary program tests the directions $z$, $y$, $x$ without the centrality condition, and for the $132$ triples left it imposes centrality and recomputes $23$-point feasibility by a row-wise search. The second program uses centrality throughout and tests $z$, $x$, $y$, as does the Lean computation. The intermediate counts therefore differ, and both end at zero (Table~\ref{tab:counts}).

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lrr@{}}
\toprule
Stage & Primary & Second \\
\midrule
Agreement on the three intersection lines & 46{,}349{,}713 & 46{,}349{,}713 \\
No collinear triple in $A\cup B\cup C$ & 5{,}639{,}103 & 5{,}639{,}103 \\
Capacity test, first direction (primary $z$; second $z$) & 42{,}700 & 2{,}995 \\
Capacity test, second direction (primary $y$; second $x$) & 1{,}861 & 22 \\
Capacity test, third direction (primary $x$; second $y$) & 132 & 0 \\
All three directions again, with centrality (primary only) & 0 & -- \\
\bottomrule
\end{tabular}
\caption{Triples of full boards remaining after each stage. A capacity test rejects a triple when $f_d\le b_d$ in that direction. Sources: \texttt{hybrid/regenerated-12.log} and \texttt{hybrid/independent/packed.log}, \texttt{residual.log}.}
\label{tab:counts}
\end{table}

\paragraph{Shared data.}
In \code{hybrid/check.sh} the primary program regenerates the $4{,}348$ full boards itself (a recorded run reading \code{results/full-12.txt} gives the same result), whereas the second program reads \code{results/full-12.txt}, the list matched by \code{CheckPool12.lean}. Both programs read the same near-full catalogue, a $191{,}491{,}296$-byte file produced by \code{nofull/near.cpp} and checked against a fixed SHA-256 hash. The program \code{nofull/audit_near.cpp} confirms that its $7{,}978{,}804$ boards are legal $23$-point boards, distinct and closed under transposition, but not that the catalogue is complete. The count is reproduced by \code{recount.cpp} and by the Lean enumeration \code{nearMasks}, which is proved complete and has $7{,}978{,}804$ entries in the recorded Lean log; the Lean proof does not read the C++ catalogue file. Completeness of the shared file follows by counting, granting the audit program and the correspondence of the two encodings.

A further run of the second program uses no $23$-point catalogue. By Lemma~\ref{lem:three}, $279$ points need three full sections in each direction; only $6$ triples survive the requirement of three full sections in every direction, all with indices $(1,1,1)$, and an on-the-fly search for $23$-point boards eliminates them, giving $a(12)\le 278$ without using the near-full catalogue (\code{hybrid/independent/upper278.log}).

Further checks in \code{hybrid/} include unit tests comparing forbidden cells for all $1{,}492{,}128$ unordered pairs of points of $\grid_{12}$ with an alternative formula, and \code{audit.py} recomputing the intersection-matching counts from the catalogues. Table~\ref{tab:bounds} records the upper bounds obtained by running the primary C++ program \code{hybrid/cross.cpp} on $n=9,\dots,12$; only $n=12$ is formalized in Lean.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}rrr>{\raggedright\arraybackslash}p{0.46\textwidth}@{}}
\toprule
$n$ & $2n^2$ & C++ elimination & Verification status \\
\midrule
$9$  & $162$ & $153$ & unformalized C++ sanity check (\texttt{hybrid/run-9.log}) \\
$10$ & $200$ & $190$ & unformalized C++ sanity check (\texttt{hybrid/run-10.log}) \\
$11$ & $242$ & $231$ & unformalized C++ sanity check (\texttt{hybrid/run-11.log}) \\
$12$ & $288$ & $276$ & Theorem~\ref{thm:main}, formalized in Lean~4 and rechecked in C++ \\
\bottomrule
\end{tabular}
\caption{Upper bounds returned by the three-direction elimination of \texttt{hybrid/cross.cpp} for $n=9,\dots,12$. Only the case $n=12$ is formalized in Lean~4; the smaller sizes are unformalized C++ sanity checks and are not claimed as new results; ArtificialZeng~\cite{zengFourLayers} reports the bounds $149$, $190$ and $231$ for $n=9,10,11$, so our value for $n=9$ is weaker than the reported one.}
\label{tab:bounds}
\end{table}

\subsection{Reproducibility and runtimes}\label{app:repro}

The repository \url{https://github.com/hogaku/no-three-in-line-3d}~\cite{ogawaGitHub} is archived on Zenodo as version~1.0.0, DOI \href{https://doi.org/10.5281/zenodo.25668039}{10.5281/zenodo.25668039}; the concept DOI for all versions is \href{https://doi.org/10.5281/zenodo.25668038}{10.5281/zenodo.25668038}~\cite{ogawaZenodo}. The code is released under the MIT License, and the reused Lean files remain under Usta's MIT license (\code{lean/LICENSE-Usta}).

Both full checks start from source. \code{lean/check276.sh} rebuilds everything in a fresh temporary directory with Lean~4.24.0 and its bundled \code{leanc}, runs the axiom audit, and prints \texttt{PASS: OrdinaryCubeBound 12 276}; it needs no Mathlib, external solver, C++ or Python. \code{hybrid/check.sh} regenerates both catalogues, checks and recounts the near-full boards, runs both cube programs, compares outputs with the recorded files, and ends with \texttt{PASS for 276 with both programs, and for 278 without a 23-point catalog.} Table~\ref{tab:runtime} gives the requirements and a clean sequential run on one machine.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.62\textwidth}@{}}
\toprule
Item & Value \\
\midrule
Requirements, Lean & Linux x86-64 or WSL2, Bash, Lean 4.24.0 with the bundled \code{leanc}; a temporary directory that allows execution, since \code{Main.so} is loaded from it; parallelism set by \texttt{JOBS} (default 12) \\
Requirements, C++ & Linux x86-64 with AVX2, GCC 13 with OpenMP, Python 3.10 or later; at least 8~GiB RAM and about 1~GiB free in an executable temporary directory; \texttt{THREADS} (default 8) \\
Measured environment & Ubuntu 24.04 (WSL2, Linux x86-64), 32 GiB RAM, 8 threads \\
Toolchain & Lean 4.24.0; g++ (C++20, AVX2, OpenMP); Python 3 \\
\code{lean/SHA256SUMS} & 42/42 files OK \\
\code{lean/check276.sh} & 922 s (about 15.4 min); 17/17 axiom checks passed; 0 \code{sorryAx} \\
\code{hybrid/check.sh} & 454 s (about 7.6 min); PASS for both programs \\
\bottomrule
\end{tabular}
\caption{Requirements and measured sequential reproduction, as reported in the repository \texttt{README.md}. The log of this sequential run is not archived; \texttt{lean/verification276.txt} is the log of an earlier concurrent build. Peak memory was not recorded.}
\label{tab:runtime}
\end{table}

In the earlier concurrent build (\code{lean/verification276.txt}), \code{CheckPool12} took 8~min~2~s and \code{Run276} 11~min~31~s, with the same axiom results. Four quick checks (about five seconds) run on every push in GitHub Actions: SHA-256 integrity of the $42$ files in \code{lean/}; \code{relax.py}, which prints \texttt{PASS 168 planes, total probability 1, all 144 marginals equal 23/144}; \code{audit.py} on the recorded runs for $n=9,\dots,12$; and the unit tests in \code{hybrid/checks.cpp}. None of these alone establishes the bound.

% Ragged-right bibliography: long URLs and commit hashes otherwise stretch lines.
{\raggedright
\bibliographystyle{plain}
\bibliography{references}
}

\end{document}